\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The consumption ordering and the dominance ordering of partitions}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\gec}{\ge_c}

\newcommand{\file}[1]{\texttt{#1}}

\title[The consumption ordering of partitions]{The consumption ordering and the dominance ordering of partitions}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A subgroup $H$ of $S_n$ consumes a partition $\lambda$ of $n$ if some set partition with block sizes $\lambda$ is preserved,
block by block, only by the identity of $H$. Ji (2018) used this refinement of the distinguishing number to define the
consumption ordering: $\lambda\gec\mu$ if every subgroup that consumes $\lambda$ also consumes $\mu$. It is contained in the
dominance ordering. Ji conjectured that the two orderings agree if $n$ is prime and differ if $n$ is composite. We show that
they agree exactly for $n=1,2,3,5$. So the first conjecture is false for every prime $p\ge7$, and the second one is true. We
also answer other questions of the same paper. For every $\lambda$ some subgroup consumes $\lambda$ and nothing above it.
But for $n=4$ and every $n\ge6$ some subgroup consumes several maximal partitions, and for $n=9$ and $\lambda=(6,3)$ no
subgroup consumes exactly the partitions below $\lambda$. With a computer we find that the smallest partition of the last kind
is $(4,2,2)$. Finally, we refute the conjectures that only abelian groups obtain all their subgroups from labelings, and
that the density of the subgroups of $S_n$ other than $A_n$ is bounded.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The ordering}

Let $S_n$ be the group of all permutations of $[n]=\{1,\dots,n\}$. We say that a permutation \emph{preserves} a set partition
of $[n]$ if it maps every block to itself. The \emph{type} of a set partition is the partition of $n$ into the sizes of its
blocks. Ji \cite{Ji} says that a subgroup $H$ of $S_n$ \emph{consumes} a partition $\lambda$ of $n$ if there is a set
partition of type $\lambda$ that is preserved only by the identity of $H$. We may also think of labels: $\lambda_i$ points get
the label $i$, and only the identity of $H$ preserves the labels. The smallest number of parts of a partition consumed by $H$
is the distinguishing number of $H$, which was introduced for graphs by Albertson and Collins \cite{AC} and for group actions
by Tymoczko \cite{Tym}.

The \emph{consumption ordering} on the partitions of $n$ is defined as follows: $\lambda\gec\mu$ if every subgroup of $S_n$
that consumes $\lambda$ also consumes $\mu$. The \emph{dominance ordering} is defined by $\lambda\ge\mu$ if
$\lambda_1+\dots+\lambda_k\ge\mu_1+\dots+\mu_k$ for all $k$, where missing parts count as $0$. Two facts are in \cite{Ji}.
First, $\lambda\gec\mu$ implies $\lambda\ge\mu$ \cite[Theorem 5.4]{Ji}, so $\gec$ is a partial ordering. Second,
$\lambda\gec\mu$ if $\mu$ is a \emph{refinement} of $\lambda$, which means that $\mu$ arises from $\lambda$ by dividing parts:
a permutation that preserves a refinement of a set partition preserves the set partition too.

For example, let $n=4$ and let $V=\{1,(12)(34),(13)(24),(14)(23)\}$ be the Klein four-group. The three elements other than $1$
move every point, so none of them preserves the blocks $\{1,2,3\},\{4\}$, and $V$ consumes $(3,1)$. But every division of the
four points into two pairs $\{a,b\},\{c,d\}$ is preserved by $(ab)(cd)$, see Figure~\ref{fig:four}. So $V$ does not consume
$(2,2)$, and $(3,1)\gec(2,2)$ is false although $(3,1)>(2,2)$ in the dominance ordering \cite[Example 5.6]{Ji}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
\foreach \s in {0,3.2} {
  \foreach \x/\y/\p in {0/1/1,1/1/2,0/0/3,1/0/4} {\node at (\s+\x,\y) {\p};}
}
\draw[rounded corners] (-0.32,1.32) -- (1.32,1.32) -- (1.32,0.68) -- (0.32,0.68) -- (0.32,-0.32) -- (-0.32,-0.32) -- cycle;
\draw[rounded corners] (0.68,-0.32) rectangle (1.32,0.32);
\draw[rounded corners] (2.88,0.68) rectangle (4.52,1.32);
\draw[rounded corners] (2.88,-0.32) rectangle (4.52,0.32);
\draw[<->] (3.4,1) -- (4,1);
\draw[<->] (3.4,0) -- (4,0);
\node at (7.6,2.0) {4};
\node at (6.9,1.2) {31};
\node at (8.3,1.2) {22};
\node at (7.6,0.4) {211};
\node at (7.6,-0.4) {1111};
\draw (7.45,1.82) -- (7.05,1.4);
\draw (7.75,1.82) -- (8.15,1.4);
\draw (7.05,1.0) -- (7.45,0.6);
\draw (8.15,1.0) -- (7.75,0.6);
\draw (7.6,0.2) -- (7.6,-0.2);
\end{tikzpicture}
\hspace{1.1cm}
\begin{tikzpicture}[scale=0.95]
\node at (0,1.6) {6};
\node at (1,1.6) {51};
\node at (2.2,2.2) {42};
\node at (2.2,1.0) {33};
\node at (3.4,2.2) {411};
\node at (4.6,2.2) {321};
\node at (4.6,1.0) {222};
\node at (5.8,2.2) {3111};
\node at (6.1,1.0) {2211};
\node at (6.1,0.1) {21111};
\node at (6.1,-0.6) {111111};
\draw (0.2,1.6) -- (0.7,1.6);
\draw (1.25,1.72) -- (1.95,2.08);
\draw (1.25,1.48) -- (1.95,1.12);
\draw (2.45,2.2) -- (3.1,2.2);
\draw (3.72,2.2) -- (4.28,2.2);
\draw (4.92,2.2) -- (5.4,2.2);
\draw (2.45,1.15) -- (4.35,2.0);
\draw (3.6,2.0) -- (4.4,1.2);
\draw (2.45,1.0) -- (4.28,1.0);
\draw (4.92,1.0) -- (5.7,1.0);
\draw (5.85,2.0) -- (6.05,1.2);
\draw (6.1,0.8) -- (6.1,0.3);
\draw (6.1,-0.1) -- (6.1,-0.4);
\end{tikzpicture}
\caption{Left: the blocks $\{1,2,3\},\{4\}$ and $\{1,2\},\{3,4\}$, and the permutation $(12)(34)$ that preserves the second
set partition. Right: the consumption ordering for $n=4$ and for $n=6$, where larger partitions are above or to the left. The
diagram for $n=6$ in \cite[Section 5]{Ji} lacks the line from $33$ to its refinement $321$. The dominance ordering has the
additional relations $31>22$ for $n=4$, and $42>33$ and $321>222$ for $n=6$.}
\label{fig:four}
\end{figure}

\subsection{Questions and answers}

The last section of \cite{Ji} has many conjectures and questions. Table~\ref{tab:answers} lists those whose answers we know,
restated in our words, with their numbers in version~2 of \cite{Ji}. Four of the answers are not ours. Grech and
Kisielewicz \cite[Theorem 1.1]{GK} determined the distinguishing numbers of all actions of symmetric groups. For $n>6$ and a
faithful action of $S_n$ the number is $2$, or $\lceil n^{1/j}\rceil$ or $\lceil(n-1)^{1/j}\rceil$ for some $j\ge1$, and they
say when each case occurs. This answers 8.1, 8.2 and 8.3. A proof of 8.10 was posted in December 2026 as an issue in a public
repository \cite{Omega}. It uses that the group $H(\lambda)$ of Lemma~\ref{lem:columns} is the automorphism group of a graph
on $n$ vertices if $\lambda\ne(n)$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lp{3.5in}p{2.05in}@{}}
\toprule
No. & conjecture or question & answer \\
\midrule
8.1 & Which faithful actions of $S_n$ have distinguishing number $n-1$? & for $n>6$: one orbit of size $n$, at least
one of size $2$, all others of size $1$ or $2$ \cite{GK} \\
8.2, 8.3 & For every $k\ge2$ and all large $n$ no faithful action of $S_n$ has distinguishing number $n-k$. & true \cite{GK} \\
8.4 & If a group has distinguishing number $r$ on $X$, is this number at most $\lceil r^{1/k}\rceil$ on $X^k$? When
are they equal? & yes, Proposition~\ref{prop:powers} \\
8.5 & If all subgroups of a group are obtained from labelings, the group is abelian. & false, Proposition~\ref{prop:labelings} \\
8.7 & For every prime $n$ the orderings $\gec$ and $\ge$ are the same. & false for all primes $n\ge7$,
Theorem~\ref{thm:orderings} \\
8.8 & If $n$ is not prime, the orderings $\gec$ and $\ge$ differ. & true for $n\ge4$, Theorem~\ref{thm:orderings} \\
8.10 & If only automorphism groups of graphs with $n$ vertices are used as subgroups, $\lambda\gec\mu$ still implies
$\lambda\ge\mu$. & true \cite{Omega} \\
8.11 & What do two subgroups have in common that consume the same partitions? & not even the order,
Proposition~\ref{prop:same} \\
8.12 & For every $\lambda$ some subgroup consumes $\lambda$ and nothing that is greater in the ordering $\gec$. & true,
Theorem~\ref{thm:fit} \\
8.13 & Is there always a unique maximal element among the partitions that a subgroup consumes? & only for
$n=1,2,3,5$, Theorem~\ref{thm:fit} \\
8.14 & For every $\lambda$ some subgroup consumes $\lambda$, all $\mu$ with $\lambda\gec\mu$, and nothing else. & false for
$n=8,9$, true for $n\le7$, Theorem~\ref{thm:exact} \\
8.21 & The density of the subgroups $G\ne A_n$ of $S_n$ is at most a constant. & false, Proposition~\ref{prop:density} \\
8.22 & Does the distinguishing polynomial or symmetric function determine the order of the group? & no,
Proposition~\ref{prop:same} \\
\bottomrule
\end{tabular}
\caption{Conjectures and questions of Ji and their answers. The numbers are those of \cite{Ji}.}
\label{tab:answers}
\end{table}

\subsection{Results}

\begin{theorem}\label{thm:orderings}
The consumption ordering and the dominance ordering on the partitions of $n$ are the same if and only if $n\in\{1,2,3,5\}$.
\end{theorem}

According to \cite{Ji} the two orderings are also the same for $n=7$. In fact they differ there in exactly one pair, $(4,2,1)$
and $(3,3,1)$.

\begin{theorem}\label{thm:fit}
\begin{enumerate}
\item[(a)] For every partition $\lambda$ of $n$ there is a subgroup of $S_n$ that consumes $\lambda$ and no partition
$\mu\ne\lambda$ with $\mu\gec\lambda$.
\item[(b)] If $n\in\{1,2,3,5\}$, then every subgroup of $S_n$ has a unique maximal element among the partitions that it
consumes. For every other $n$ there is a subgroup of $S_n$ for which this is not the case.
\end{enumerate}
\end{theorem}

We call a subgroup of $S_n$ an \emph{exact fit} for $\lambda$ if the partitions that it consumes are exactly the partitions
$\mu$ with $\lambda\gec\mu$.

\begin{theorem}\label{thm:exact}
\begin{enumerate}
\item[(a)] The partition $(6,3)$ of $9$ has no exact fit.
\item[(b)] The partition $(4,2,2)$ of $8$ has no exact fit \textup{(computer-assisted)}.
\item[(c)] All other partitions of numbers $n\le8$ have an exact fit \textup{(computer-assisted)}.
\end{enumerate}
\end{theorem}

The proofs of the two theorems before and of part (a) do not use a computer.

\section{The columns of a diagram}

If an element $h\ne1$ of a group preserves a set partition, then so does a power of $h$ that has prime order. We shall use this several times.

\begin{lemma}\label{lem:columns}
Fill the cells of the diagram of $\lambda$ with the numbers $1,\dots,n$, and let $H(\lambda)$ be the group of all permutations
that map every column to itself. Then $H(\lambda)$ consumes $\mu$ if and only if $\lambda\ge\mu$.
\end{lemma}

\begin{proof}
If two points of a column lie in the same block, then the permutation that exchanges them preserves the set partition. If
every block has at most one point in common with every column, then only the identity of $H(\lambda)$ preserves the set
partition. So $H(\lambda)$ consumes $\mu$ if and only if there is a set partition of type $\mu$ with the property that no
block contains two points of the same column. Suppose that there is one. The first $k$ blocks contain at most $\min(k,c)$ points
of a column of length $c$. The sum of these numbers over all columns is $\lambda_1+\dots+\lambda_k$, hence $\lambda\ge\mu$. This is
the proof of \cite[Theorem 5.4]{Ji}.

Now let $\lambda\ge\mu$. The rows of the diagram form a set partition of type $\lambda$ with the property. One gets from
$\lambda$ to $\mu$ by steps in which a part $p$ and a part $q\le p-2$, where $q=0$ is allowed, are replaced by $p-1$ and $q+1$
\cite[Proposition 2.3]{Bry}. Let $P$ and $Q$ be blocks of sizes $p$ and $q$. More columns meet $P$ than $Q$. So there is a
column that meets $P$ and not $Q$, and we can move its point from $P$ to $Q$. The new set partition has the property.
\end{proof}

\section{Where the two orderings agree}

\begin{proposition}\label{prop:two}
Let $n\ge4$. Then $(n-1,1)\gec(n-2,2)$ if and only if $n$ is not a power of $2$.
\end{proposition}

\begin{proof}
Suppose that $H$ consumes $(n-1,1)$ and not $(n-2,2)$. Then there is a point $x$ such that only the identity of $H$ fixes $x$,
so $H$ has at most $n$ elements. For every point $y\ne x$ there is an element $h_y\ne1$ of $H$ that maps $\{x,y\}$ to itself. It
moves $x$, so it exchanges $x$ and $y$, and $h_y^2$ fixes $x$, so $h_y^2=1$. Together with the identity these are $n$
elements. Hence $H$ has $n$ elements and all of them satisfy $h^2=1$. So $H$ is an elementary abelian $2$-group and $n$ is a power of
$2$. Conversely, let $n$ be a power of $2$ and let an elementary abelian $2$-group of order $n$ act on itself by translations.
Only the identity fixes a point, and every pair $\{x,y\}$ is mapped to itself by the translation that takes $x$ to $y$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orderings}]
For $n=4$ the orderings differ by the example in the introduction. Let $n\ge6$, let $V$ be the Klein four-group on
$\{1,2,3,4\}$ as above, and let $H=V\times S$, where $S$ is the group of all permutations of $\{5,\dots,n\}$. Let
\[
  \lambda=(4,2,1,\dots,1)\qquad\text{and}\qquad\mu=(3,3,1,\dots,1),
\]
both with $n-4$ parts. Then $\lambda>\mu$ in the dominance ordering. We claim that $H$ consumes $\lambda$ and not $\mu$.

Take the blocks $\{1,2,3,5\},\{4,6\},\{7\},\dots,\{n\}$. If $h\in H$ preserves them, then $h$ fixes the points $5,\dots,n$, because
they lie in different blocks. Moreover, $h$ maps $\{1,2,3\}$ to itself, so it fixes the point $4$. The only such element is the
identity. Thus $H$ consumes $\lambda$.

Suppose that a set partition of type $\mu$ is preserved only by the identity of $H$. Then no two of the $n-4$ points $5,\dots,n$
lie in the same block, since otherwise the permutation that exchanges them preserves the blocks. There are $n-4$ blocks, so each of them
contains exactly one of these points. Without these points the block sizes are $2,2,0,\dots,0$. So the points $1,2,3,4$ are divided into two pairs
$\{a,b\}$ and $\{c,d\}$, and $(ab)(cd)\in V$ preserves all blocks, a contradiction.

It remains to show that the orderings agree for $n\le3$ and $n=5$. In these cases the dominance ordering is a chain. By
\cite[Theorem 5.4]{Ji} it is enough to show that $\lambda\gec\mu$ for any two neighbors $\lambda>\mu$ in the chain. For $n\le3$ every
partition is a refinement of the one before. For $n=5$ the chain is
\[
  5>41>32>311>221>2111>11111 .
\]
Here $41\gec32$ holds by Proposition~\ref{prop:two}, and all other steps except $311>221$ are refinements.

Let $H$ consume $(3,1,1)$, and suppose that $H$ does not consume $(2,2,1)$. There are points $a\ne b$ such that only the
identity of $H$ fixes both. Let $K$ be the stabilizer of $a$ in $H$. Only the identity of $K$ fixes $b$, so $K$ has at most four elements, and
if it has four, then it acts transitively on the four points other than $a$. For each of the three ways to divide these four points into two
pairs $\{d,e\},\{f,g\}$ there is an element of $K$ other than the identity that preserves both pairs. It is $(de)$, $(fg)$ or
$(de)(fg)$. These elements are different for the three ways. So $K$ has three elements of order $2$, and it is a Klein four-group that
acts regularly on the four points. If $H$ fixes $a$, then $H=K$, and only the identity of $H$ fixes $b$. Then $\{b\}$ and two arbitrary
pairs of the other points form a set partition of type $(2,2,1)$ that is preserved only by the identity, a contradiction. So
$H$ moves $a$, is transitive, and has $5\cdot4=20$ elements. The number of its subgroups of order $5$ is a divisor of $4$ and congruent to $1$
modulo $5$. So there is only one, and $H$ is contained in its normalizer. If we identify the points with $\ZZ/5$ such that
this subgroup acts by translations, the normalizer consists of the $20$ maps $x\mapsto cx+d$ with $c\ne0$. In it the stabilizers of points are
cyclic of order $4$. But $K$ is not cyclic, a contradiction.
\end{proof}

\section{Best fits}

\subsection{Proof of Theorem~\ref{thm:fit}}

(a) The group $H(\lambda)$ of Lemma~\ref{lem:columns} consumes $\lambda$. If $\mu\gec\lambda$ and $\mu\ne\lambda$, then
$\mu>\lambda$ in the dominance ordering, so $\lambda\ge\mu$ is false and $H(\lambda)$ does not consume $\mu$.

(b) Every subgroup consumes $(1,\dots,1)$. For $n\in\{1,2,3,5\}$ the ordering $\gec$ is a chain, so there is a unique maximal
element. For $n=4$ the group $\{1,(12)\}$ consumes $(3,1)$ and $(2,2)$, but not $(4)$. Both are maximal because
$(3,1)\gec(2,2)$ is false. For $n\ge6$ let $H$ be the group of the $12$ symmetries of a regular hexagon with the vertices
$0,1,\dots,5$ in this order, acting on the vertices and fixing $n-6$ more points. Only the identity fixes the vertices $0$ and $1$, so $H$ consumes $(n-2,1,1)$. The
distances between the vertices $0$, $1$, $3$ are all different, so only the identity maps $\{0,1,3\}$ to itself, and
$H$ consumes $(n-3,3)$. Suppose that there is only one maximal element $\nu$. Then $\nu\gec(n-2,1,1)$ and $\nu\gec(n-3,3)$. By the
second relation $\nu$ has at most two parts, and by the first one $\nu_1\ge n-2$. So $\nu$ is $(n)$, $(n-1,1)$ or $(n-2,2)$. But
every vertex is fixed by a reflection, every pair of vertices is mapped to itself by a reflection, and the other $n-6$ points
are fixed by $H$. So $H$ consumes none of these three partitions, a contradiction. \qed

\subsection{Two groups}

For $r,m\ge2$ let $G(r,r,m)$ be the group of all permutations
\[
  (i,u)\mapsto(\sigma(i),\,u+a_{\sigma(i)})\qquad(1\le i\le m,\ u\in\ZZ/r)
\]
of $rm$ points, where $\sigma\in S_m$ and $a\in(\ZZ/r)^m$ with $a_1+\dots+a_m=0$. It has $r^{m-1}m!$ elements and belongs to a well known series of
complex reflection groups \cite{ST}. The group $G(2,2,2)$ is the Klein four-group $V$ on four points, and $G(2,2,4)$ is the Weyl group of type
$D_4$, acting on the eight vectors $\pm e_i$.

\begin{lemma}\label{lem:graphs}
Let $\pi$ be a set partition of the $2m$ points of $G(2,2,m)$. Draw a graph whose vertices are the blocks and which has $m$ edges:
the $i$th edge joins the block of $(i,0)$ and the block of $(i,1)$, and it is a loop if they are the same. Then only the
identity of $G(2,2,m)$ preserves $\pi$ if and only if no two edges have the same ends and there is at most one loop.
\end{lemma}

\begin{proof}
If the edges $i\ne j$ have the same ends and are not loops, then for a suitable $c$ the points $(i,u)$ and $(j,u+c)$ lie in the
same block for both $u$. The permutation that exchanges $(i,u)$ and $(j,u+c)$ belongs to $G(2,2,m)$, with $a_i=a_j=c$, and preserves $\pi$. If the
edges $i\ne j$ are loops, then the permutation that exchanges $(i,0)$ and $(i,1)$ and also $(j,0)$ and $(j,1)$ does the same. Conversely, let no two
edges have the same ends and let there be at most one loop. A permutation in $G(2,2,m)$ that preserves $\pi$ maps every
edge to an edge with the same ends, so $\sigma=1$. We have $a_i=0$ if the $i$th edge is not a loop. Since the sum of all $a_i$ is $0$
and there is at most one loop, all $a_i$ are $0$.
\end{proof}

The degrees of the vertices, where a loop counts twice, are the sizes of the blocks. A graph with three vertices and four
edges that satisfies the two conditions consists of a triangle and a loop, with degrees $4,2,2$. So $G(2,2,4)$ consumes
$(4,2,2)$ but not $(3,3,2)$. It also consumes $(5,1,1,1)$: take three edges from one vertex to three others and a loop at the first
vertex.

\begin{lemma}\label{lem:G333}
The group $G=G(3,3,3)$ consumes $(6,3)$ but not $(5,4)$.
\end{lemma}

\begin{proof}
A set $U$ of points is given by the three sets $U_i=\{u:(i,u)\in U\}\subseteq\ZZ/3$. An element of $G$ maps $U$ to
itself if and only if $U_{\sigma(i)}=U_i+a_{\sigma(i)}$ for all $i$. Let $|U_1|=2$, $|U_2|=1$ and $U_3=\emptyset$. If an element of $G$ maps $U$ to itself,
then $\sigma=1$ because the sizes are different, $a_1=0$ because a set of two elements of $\ZZ/3$ is not mapped to itself by a
translation, $a_2=0$, and $a_3=-a_1-a_2=0$. So $G$ consumes $(6,3)$.

Let $|U|=4$. Up to the numbering the sizes of $U_1,U_2,U_3$ are $3,1,0$ or $2,2,0$ or $2,1,1$. In the first case take $\sigma=1$ and $a=(1,0,-1)$. In
the other two cases there are $i\ne j$ such that $U_i$ and $U_j$ both have two elements or both have one element. Then
$U_j=U_i+c$ for some $c$. Take $\sigma=(ij)$, $a_j=c$, $a_i=-c$, and $0$ for the third number. In all cases we get an element
of $G$ other than the identity that maps $U$ to itself. So $G$ does not consume $(5,4)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:exact}(a)}

\begin{proposition}\label{prop:nine}
Every subgroup of $S_9$ that consumes $(6,3)$ also consumes $(5,4)$ or $(7,1,1)$.
\end{proposition}

This proves Theorem~\ref{thm:exact}(a). Indeed, let $H$ be an exact fit for $(6,3)$. By Lemma~\ref{lem:G333} the relation $(6,3)\gec(5,4)$ is
false, and $(6,3)\gec(7,1,1)$ is false because $6<7$. So $H$ consumes $(6,3)$, but neither $(5,4)$ nor $(7,1,1)$.

\begin{proof}[Proof of Proposition~\ref{prop:nine}]
Suppose that $H$ consumes $(6,3)$, but neither $(5,4)$ nor $(7,1,1)$. Then there is a set $T=\{x,y,z\}$ of three points such that only the
identity of $H$ maps $T$ to itself. Since $H$ does not consume $(7,1,1)$, we have:
\begin{enumerate}
\item[(1)] For any two points there is an element of $H$ other than the identity that fixes both.
\end{enumerate}
Let $p\notin T$. Since $H$ does not consume $(5,4)$, an element of prime order of $H$ maps the four points of $T\cup\{p\}$ among themselves. It
does not map $T$ to itself, so it moves $p$. Its order can only be $2$ or $3$. Thus:
\begin{enumerate}
\item[(2)] For every $p\notin T$ there is an element $h_p\in H$ of order $2$ or $3$ that maps $T\cup\{p\}$ to itself and $p$ into $T$.
\end{enumerate}
In particular, every orbit of $H$ contains a point of $T$, and $H$ has at most three orbits.

\emph{Three orbits.} Let $X$ be the orbit of $x$, and let $K$ be the group of all elements of $H$ that fix $y$ and $z$. Only the identity of
$K$ fixes $x$. For $p\in X\setminus\{x\}$ the element $h_p$ fixes $y$ and $z$, which are alone in their orbits within $T\cup\{p\}$, and it exchanges $x$ and $p$, so
it has order $2$. Hence $K$ is transitive on $X$, has $|X|$ elements, and all of them except the identity are of the form $h_p$. So
$|X|$ is a power of $2$. By (1) it is not $1$. Therefore $|X|$ is even. The same is true for the two other orbits, but the sum of the
three numbers is $9$, a contradiction.

\emph{Two orbits.} Let $x,y\in X$ and $z\in Z$, where $X$ and $Z$ are the orbits. Let $K$ be the group of all elements of $H$ that map
$\{x,y\}$ to itself. Only the identity of $K$ fixes $z$. For $p\in Z\setminus\{z\}$ the element $h_p$ belongs to $K$ and exchanges $z$ and $p$. As
before, $|Z|=|K|$ is a power of $2$ and not $1$. Since $|X|\ge2$, the number $q=|X|=9-|Z|$ is $7$ or $5$. Let $L$ be the stabilizer of
$z$ in $H$. Only the identity of $L$ maps $\{x,y\}$ to itself. So $L$ acts faithfully on $X$, and $|L|\le q(q-1)/2$. The prime $q$ divides $|H|=|Z|\,|L|$ and not $|Z|$,
hence $|L|=qs$ with $s\le(q-1)/2\le3$. The number of subgroups of order $q$ of $L$ divides $s$ and is congruent to $1$ modulo $q$, so it is $1$. We
identify $X$ with $\ZZ/q$ such that this subgroup consists of the translations. Then $L$ consists of the maps $u\mapsto cu+d$, where $c$ runs through a group
$C$ of $s$ numbers and $d$ is arbitrary. If $s$ is even, then $-1\in C$, and $u\mapsto x+y-u$ is an element of $L$ that maps $\{x,y\}$ to itself, a
contradiction. So $s$ is odd. Now let $p\in X\setminus\{x,y\}$. The element $h_p$ fixes $z$, so it is in $L$. Since $|L|$ is odd, $h_p$ has order
$3$ and permutes $x,y,p$ cyclically. Hence $s=3$ and $q=7$. One of $h_p$ and $h_p^{-1}$ maps $x$ to $y$ and $y$ to $p$. But there are only two maps
$u\mapsto cu+d$ with $c\in C\setminus\{1\}$ that take $x$ to $y$, and there are five points $p$, a contradiction.

\emph{One orbit.} Let $H_x$ be the stabilizer of $x$ in $H$ and $s=|H_x|$, so $|H|=9s$. The images of $T$ under the elements of $H$ are different sets, so
$9s\le\binom93=84$ and $s\le9$. By (1) all orbits of $H_x$ on the eight other points have fewer than $s$ elements. So $s\ne1$, and $s$ is not a prime, since otherwise
these orbits would have one element each. Thus $s\in\{4,6,8,9\}$.

First suppose that $H$ has a normal subgroup $M$ of order $3$. Its orbits are three sets $B_1,B_2,B_3$ of three points, and $H$ permutes them. If $T=B_i$, then $M$ maps $T$ to
itself. If $T$ contains two points of $B_i$ and a point $v$ of $B_j$, let $u$ be the third point of $B_i$. By (1) an element $g\ne1$ of $H$ fixes $u$ and $v$. It maps $B_i$ and
$B_j$ to themselves, so it maps $T$ to itself. If $T$ contains a point of each $B_i$, then so do its images under $H$. But there are only $27$ such sets and $|H|\ge36$, so an element $g\ne1$ of $H$ maps
$T$ to itself. In all cases this is a contradiction.

Now we show that $H$ has such a subgroup $M$, with one exception. Let $P$ be a Sylow $3$-subgroup of $H$. It is transitive, because the number of points is a power of $3$. If $s$ is $6$ or $9$, then
$P$ has order $27$ and index $2$ in $H$, or $P=H$. So $P$ is normal in $H$, and so is its center $M$. Since $P$ is transitive, no element of $M$ except the identity has a fixed point, so $M$ has order $3$ or $9$. If it has order
$9$, then it is transitive, and only its own elements commute with all its elements; but $P$ is larger. So $M$ has order $3$.

If $s$ is $4$ or $8$, then $P$ has order $9$. If $P$ is not normal in $H$, then $H$ has four Sylow $3$-subgroups, because their number divides $8$ and is congruent to $1$ modulo $3$. The group $H$ permutes them
transitively, and $P$ fixes only one of them. So the image of $H$ in $S_4$ has $12$ or $24$ elements, and the kernel of $H\to S_4$ has $3$ or $6$. A group of order $3$ or $6$ has exactly one subgroup of order $3$, and
this one is normal in $H$. If $P$ is normal and cyclic, then its subgroup of order $3$ is normal in $H$.

There remains the case that $s$ is $4$ or $8$ and $P$ is normal and not cyclic. We identify the points with the elements of $P=\FF_3^2$ and $x$ with $0$ such that $P$ acts by translations. Then $H_x$ is a
subgroup of $GL_2(3)$. By (1) every vector $v\ne0$ is fixed by an element $g\ne1$ of $H_x$. The other eigenvalue of $g$ is $-1$, since otherwise $g$ would have order $3$. So $g$ is a reflection that fixes only the vectors
$0$ and $\pm v$. Hence $H_x$ contains at least four reflections, and $s=8$. The only reflections that commute with a reflection $g$ are $g$ and $-g$. So $H_x$ is not abelian, and since the quaternion group has only one element of
order $2$, it is a dihedral group. The element of order $2$ in its center commutes with all reflections, so it is not a reflection, and the reflections are the four other elements of order $2$. Two of them that commute are of the form
$g$ and $-g$. In a basis of eigenvectors of $g$ the matrices in $H_x$ that commute with $g$ are $\pm1$ and $\pm g$. They form a subgroup of index $2$, which is normal. So the four other matrices exchange $g$ and $-g$ and thus the two axes, and $H_x$ consists of the
eight matrices with one entry $\pm1$ in each row and column. Every permutation of $\FF_3$ has the form $u\mapsto\pm u+d$. Therefore $H$ is the group of order $72$ that is generated by the permutations of the rows, the permutations of
the columns, and the transposition of the $3\times3$ grid $\FF_3^2$. It permutes the following classes of sets of three points: the $6$ rows and columns, the $6$ sets that meet every row and every column, the $36$ sets of three points in two
rows and two columns, and the $36$ other ones. Each class has fewer than $72$ elements. So an element $g\ne1$ of $H$ maps $T$ to itself, a contradiction.
\end{proof}

\section{Other questions of the same paper}\label{sec:other}

\subsection{Labelings}

Let $\Gamma$ be a finite group that acts faithfully on a finite set $X$. A subgroup of $\Gamma$ is \emph{obtained from a labeling} of $X$ if it consists of all elements of $\Gamma$ that preserve the
labels. Theorem~4.3 of \cite{Ji} says that all subgroups of an abelian group are obtained in this way, for every action, and Conjecture~8.5 says that this characterizes abelian groups. In fact, being abelian is neither necessary nor
sufficient.

\begin{proposition}\label{prop:labelings}
\begin{enumerate}
\item[(a)] If only the identity of $\Gamma$ fixes some point $x\in X$, then every subgroup of $\Gamma$ is obtained from a labeling with two labels. In particular, this holds for every finite group acting on itself by translations.
\item[(b)] It also holds for all faithful actions of the quaternion group $Q_8$ of order $8$.
\item[(c)] The subgroup $\{1,(12)(34)\}$ of $\{1,(12),(34),(12)(34)\}$ is not obtained from any labeling of the four points.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $H$ be a subgroup. Give the points $h(x)$, $h\in H$, the label $1$ and all other points the label $2$. Then $H$ preserves the labels. If $g\in\Gamma$ preserves them, then $g(x)=h(x)$ for some
$h\in H$, so $h^{-1}g$ fixes $x$ and $g=h$. (b) Every subgroup of $Q_8$ other than $1$ contains the element $-1$. There is a point $x$ that is moved by $-1$, and only the identity fixes it. (c) If $(12)(34)$ preserves the labels, then
$1$ and $2$ have the same label, and $(12)$ preserves the labels too.
\end{proof}

So Theorem~4.3 of \cite{Ji} needs an additional assumption, for example the one in (a).

\subsection{Density}

The \emph{density} of a subgroup $G$ of $S_n$ is the least $k$ such that $G$ is the group of all elements of $S_n$ that preserve some set partition of $[n]^k$ \cite[Definition 6.10]{Ji}. The best choice is the set partition into the orbits of $G$. So the
density is the least $k$ such that $G$ is equal to its $k$-closure in the sense of Wielandt, see \cite{OPVV}. It is at most $n-1$ \cite[Theorem 6.8]{Ji}.

\begin{proposition}\label{prop:density}
Let $n\ge4$. The group $G$ of the even permutations of $\{1,\dots,n-1\}$, as a subgroup of $S_n$, has density $n-2$.
\end{proposition}

\begin{proof}
Let $k\le n-3$ and let $G'$ be the group of all permutations of $\{1,\dots,n-1\}$. For a $k$-tuple of points there are two points among $1,\dots,n-1$ that do not occur in it. The permutation $\tau$ that exchanges them fixes the
tuple, and $G'=G\cup G\tau$. So $G$ and $G'$ have the same orbits on $[n]^k$ and preserve the same set partitions of $[n]^k$. Hence the density of $G$ is at least $n-2$. For $k=n-2$ let one block consist of the tuples $(g(1),\dots,g(n-2))$ with $g\in G$, let a
second one consist of the tuple $(n,\dots,n)$, and let a third one contain all other tuples. If $h$ preserves these blocks, then it fixes $n$, and there is a $g\in G$ such that $g^{-1}h$ fixes $1,\dots,n-2$ and $n$. So $h=g$.
\end{proof}

There are also primitive examples. The same argument shows that $A_m$, acting on the $n=\binom m2$ pairs of $m\ge5$ letters, has density at least $\lfloor m/2\rfloor$ in $S_n$.

\subsection{Distinguishing labelings}

A labeling of $[n]$ is \emph{distinguishing} for a subgroup $H$ if only the identity of $H$ preserves the labels.

\begin{proposition}\label{prop:same}
If two subgroups of $S_n$ have the same elements of prime order, then they have the same distinguishing labelings. For example, this holds for the cyclic groups generated by $(1234)$ and by $(13)(24)$.
\end{proposition}

\begin{proof}
The first statement is clear from the remark in Section~2. The only element of prime order in the first group is $(1234)^2=(13)(24)$.
\end{proof}

So these two subgroups of $S_4$, of orders $4$ and $2$, consume the same partitions. They also have the same distinguishing polynomial and the same distinguishing symmetric function, since these count the distinguishing labelings
\cite[Section 7]{Ji}.

\subsection{Powers}

Question~8.4 can be read in two ways. In \cite[Section 4]{Ji} the action on $X^k$ stands for labelings of $X$ by $k$-tuples of labels. One can also take $X^k$ as the set of $k$-tuples of points.

\begin{proposition}\label{prop:powers}
Let $\Gamma\ne1$ act faithfully on $X$ with distinguishing number $r$, and let $k\ge2$. The least $d$ such that some labeling of $X$ by elements of $\{1,\dots,d\}^k$ is preserved only by the identity is $\lceil r^{1/k}\rceil$. The distinguishing
number of $\Gamma$ on the set of $k$-tuples of points is $2$. So it is at most $\lceil r^{1/k}\rceil$, with equality if and only if $r\le2^k$.
\end{proposition}

\begin{proof}
There are $d^k$ labels, and this is enough if and only if $d^k\ge r$. For the second statement choose a linear ordering of $X$ and give a tuple the label $1$ if its first element is smaller than its second one, and the label $2$ otherwise. An
element that preserves these labels preserves the ordering, so it is the identity.
\end{proof}

\section{What was computed}\label{sec:computer}

Three programs accompany this paper. They share no code. The program \file{subgroups.cpp} (C++) lists all subgroups of $S_n$ for $n\le9$ up to conjugacy, computes what they consume, and derives the consumption ordering. It finds $1$, $2$, $4$, $11$, $19$,
$56$, $96$, $296$ and $554$ classes, which are the known numbers \cite{OEIS}. Table~\ref{tab:pairs} shows the result.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
$n$ & relations $\lambda>\mu$ of the dominance ordering that fail for $\gec$ & no exact fit \\
\midrule
$4$ & $31>22$ & \\
$6$ & $42>33$, $321>222$ & \\
$7$ & $421>331$ & \\
$8$ & $71>62$, $62>53$, $53>44$, $431>422$, $422>332$, $4211>3311$, $3221>2222$ & $422$ \\
$9$ & $63>54$, $531>522$, $531>441$, $522>333$, $432>333$, $42111>33111$ & $63$, $531$, $522$ \\
\bottomrule
\end{tabular}
\caption{The two orderings for $n\le9$, and the partitions without an exact fit. For $n\le3$ and $n=5$ there are no such relations.}
\label{tab:pairs}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:exact}\textup{(b) and (c)}, computer-assisted]
Let $H$ be an exact fit for $(4,2,2)$. By Lemma~\ref{lem:graphs} the relation $(4,2,2)\gec(3,3,2)$ is false, and $(4,2,2)\gec(5,1,1,1)$ is false because $4<5$. So $H$ consumes $(4,2,2)$, but
neither $(3,3,2)$ nor $(5,1,1,1)$. According to \file{subgroups.cpp} there is no such subgroup: up to conjugacy $G(2,2,4)$ is the only subgroup of $S_8$ that consumes $(4,2,2)$ and not $(3,3,2)$, and it consumes $(5,1,1,1)$.

The Python program \file{second\_check.py} confirms this without a list of subgroups. It fixes a set partition $\pi$ of type $(4,2,2)$ that only the identity of $H$ preserves. Every set partition $\tau$ of type $(3,3,2)$ or $(5,1,1,1)$ has to be
preserved by an element of prime order of $H$. The search starts with the trivial group. As long as there is a $\tau$ that is preserved only by the identity of the present group, it adds an element of prime order that preserves $\tau$, in all possible
ways, and it drops a group as soon as an element other than the identity preserves $\pi$. In the first step it is enough to add one element from every class under the symmetries of $\pi$ and $\tau$. The search ends after $120$ groups without a subgroup of the kind we want.

If no relation $\lambda\ge\mu$ fails for $\gec$, then the group of Lemma~\ref{lem:columns} is an exact fit for $\lambda$. For the $10$ other partitions $\lambda\ne(4,2,2)$ of $n\le8$ in Table~\ref{tab:pairs} the file \file{data.json} contains an exact fit.
\end{proof}

With the same kind of search \file{second\_check.py} obtains the whole ordering and the partitions without an exact fit for $n\le9$, in agreement with Table~\ref{tab:pairs}. It also confirms Proposition~\ref{prop:nine}, here with $1101$ groups. The Python program
\file{verify.py} lists all subgroups again for $n\le7$, for example $11300$ subgroups of $S_7$, and confirms Theorems~\ref{thm:orderings}, \ref{thm:fit} and~\ref{thm:exact}(c) for these $n$. It also checks from the definition, for every relation in Table~\ref{tab:pairs}, a
subgroup that consumes $\lambda$ and not $\mu$, and the groups and examples in the proofs. Both Python programs need no additional packages and run for less than a minute. The whole ordering for $n=9$ is an option of \file{second\_check.py} that takes some
minutes.

\section{Open questions}

Is there a rule that decides from the parts of $\lambda$ and $\mu$ whether $\lambda\gec\mu$? This is Question~8.9 of \cite{Ji}, and Table~\ref{tab:pairs} may help. Is there a partition without an exact fit for every $n\ge8$? We do not know a proof of
Theorem~\ref{thm:exact}(b) by hand. For which $n$ do the two orderings agree if only automorphism groups of graphs with $n$ vertices are used as subgroups?

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.

\end{document}